\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1.05in]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\HH}{\mathcal H}
\newcommand{\KK}{\mathcal K}

\newcommand{\av}{\operatorname{av}}
\newcommand{\ess}{\operatorname{ess}}

\newcommand{\spclass}{\mathfrak S}
\title{Universal Spectral Transplantation into Planar Neumann Laplacians}
\author{requirebuzz}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Every nonnegative self-adjoint operator on a separable Hilbert space can be
transplanted, after adjoining a compact-resolvent summand, into the Neumann
Laplacian of a bounded planar rectifiable Jordan domain. In suitable unitary
coordinates the difference of the first resolvents is in every Schatten
class and has arbitrarily small trace norm. This gives simultaneous
prescription of an arbitrary closed essential spectrum in the nonnegative
half-line and an arbitrary measurable absolutely continuous multiplicity
on it. The construction realizes positive Jacobi blocks by rooms and
passages. An oblique form decomposition handles unbounded direct sums
and avoids imposing Sobolev regularity on a Hilbert-space orthogonal
projection.
\end{abstract}

\section{Result and context}

For a domain $\Omega$, the Neumann Laplacian $A=-\Delta_\Omega^N$ is the
operator of the closed form $Q_\Omega(u)=\int_\Omega|\nabla u|^2$ on
$H^1(\Omega)$. Here $\spclass_p$ denotes the compact operators with
$p$-summable singular values, including $0<p<1$ with the usual
quasi-norm interpretation.

\begin{theorem}\label{thm:main}
Let $H\ge0$ be a self-adjoint operator on a separable Hilbert space
$\HH$, and let $\epsilon>0$. There are a bounded rectifiable Jordan
domain $\Omega\subset\R^2$, a nonnegative compact-resolvent
operator $D$ on a separable Hilbert space $\KK$, and a unitary
$U:\HH\oplus\KK\longrightarrow L^2(\Omega)$ such that
\[
 U^*(A+1)^{-1}U-\big((H\oplus D)+1\big)^{-1}
 \in \bigcap_{p>0}\spclass_p
\]
and the difference has trace norm less than $\epsilon$.
In particular, $\sigma_{\ess}(A)=\sigma_{\ess}(H)$ and the
absolutely continuous parts of $A$ and $H$ are unitarily equivalent.
\end{theorem}

Hempel, Seco and Simon \cite[Theorem~3.6 and Corollary~3.7]{HSS}
already realized every closed essential set in the nonnegative
half-line on a bounded connected planar domain. Their comparison
uses a trace-class difference of squared resolvents and their
models have no absolutely continuous spectrum. Simon's bounded
jelly-roll domain has absolutely continuous spectrum
$[0,\infty)$ of constant multiplicity two \cite[Theorem]{Simon};
Davies and Simon constructed explicit absolutely continuous
spectra on unbounded horns \cite{DaviesSimon}. Evans and Sait\={o}
compared essential spectra of domains and associated
Sturm--Liouville operators on trees \cite[Theorem~5.12 and
Section~6]{EvansSaito}. The assertion here is the simultaneous
specification of absolutely continuous multiplicity and the
first-resolvent comparison for an arbitrary input operator, with
a compact-resolvent summand and a rectifiable Jordan boundary.

\section{The Jacobi model and its geometry}

Replace $H$ on $\ker H$ by a positive diagonal operator whose
entries are summable in every positive power and whose sum is
as small as desired. The first resolvents differ there by the
diagonal entries $b_j/(1+b_j)$ up to sign. It therefore suffices
to construct the domain for the modified $H$ and add the error
at the end.

By the cyclic spectral theorem, decompose the modified operator
into cyclic multiplication operators. Restrict each cyclic
measure to the dyadic intervals $[2^k,2^{k+1})$, $k\in\mathbf Z$,
discarding zero measures. Each resulting cyclic multiplication
operator has a compact spectral support bounded away from zero.
Polynomials are dense in the corresponding $L^2$ space; the
orthonormal polynomial basis gives a Jacobi matrix, and alternating
the signs of the basis vectors makes the off-diagonal entries negative.
Finite support gives a finite matrix. Thus the modified operator
is unitarily equivalent to
\[
 J_*=\bigoplus_{i\ge1} J_i,\qquad
 0<\delta_i I\le J_i\le M_i I,\quad M_i\ge1 ,
\]
with a finite or countable index set. A block is finite or
one-sided infinite and its off-diagonal entries are $-a_{i,n}$,
where $a_{i,n}>0$ whenever the next entry exists.

Write $g_i=J_i^{-1}e_0$ and $q_i=1-\delta_i/M_i<1$.
The operator $I-J_i/M_i$ has nonnegative entries and norm at
most $q_i$. The first term of its Neumann series that can reach
the $n$th position is the $n$th power, and the connecting
product is positive. Consequently
\[
 g_{i,n}>0,\qquad
 g_{i,n}\le \delta_i^{-1}q_i^n,\qquad
 g_{i,0}\ge M_i^{-1}.
\]
For a scalar block one can simply take $M_i>\delta_i$ if necessary.

Place a rectangular hub $R_H=(-1,0)\times(-1,1)$. At heights
$2^{-i}$ on its right side use disjoint horizontal lanes of
half-width $2^{-i-5}$. In lane $i$, a succession of rooms and
necks is centered on the horizontal axis of the lane. Choose
$q_i<\nu_i<1$. For a parameter $\ell_i>0$ the $n$th room and
its outgoing neck both have horizontal length $\ell_i\nu_i^n$.
The attachment neck from the hub to the root has length $\ell_i$.
A scalar or finite block ends in the last room.

Let $m_x$ denote room area, $l_x$ room length, and $w_x$ room
half-width. Write $L_e$ for neck length and $z_e$ for neck
half-width. For a small parameter $\zeta_i>0$ set
\[
 \begin{aligned}
 m_{i,n}&=\zeta_i g_{i,n}^2,&
 k_{i,n}&=\zeta_i a_{i,n}g_{i,n}g_{i,n+1},&
 k_i^{\rm att}&=\zeta_i g_{i,0},\\
 w_x&=\frac{m_x}{2l_x},&
 z_e&=\frac{k_e L_e}{2}. &&
 \end{aligned}                                                    \tag{2.1}\label{eq:geo}
\]
Here $k_e$ is the edge conductance. At every nonhub end $x$
of a neck in branch $i$, the ratios $k_e/m_x$ are at most $M_i$.
Indeed, $J_i g_i=e_0$ expresses the diagonal entry at each
node as the sum of the adjacent positive rates, including
$1/g_{i,0}$ at the root. Thus
$z_e/w_x=(k_e/m_x)L_el_x$ is less than $1/4$ when
$M_i\ell_i^2<1/4$. Choose $\ell_i$ also with
$\ell_i/(1-\nu_i)<2^{-i-4}$. Next shrink $\zeta_i$ to ensure
$w_x\le l_x$, the lane restrictions, and
$\sum_n w_{i,n}<2^{-i-6}$. These are possible since
\[
 w_{i,n}\le
 \frac{\zeta_i}{2\ell_i\delta_i^2}(q_i^2/\nu_i)^n,\qquad
 \frac{w_{i,n}}{l_{i,n}}\le\frac{\zeta_i}{2\ell_i^2\delta_i^2}.
\]
The opening at the hub is also made smaller than the lane.

Include all open room and neck interiors and all open matching
apertures. The result is open (every interior aperture point
has a disk in this union). On each branch the upper and lower
external step arcs have monotone horizontal progress and are
joined only at the last cap or at the limiting tip. In the
infinite case the widths tend to zero and the lengths are summable.
Replace the hub apertures on the right edge by these external
arcs. Disjoint lanes give injectivity off the common endpoint
that closes the curve. The arcs have diameters tending to zero,
so the only interbranch accumulation point is $(0,0)$ and the
replacement is a continuous simple closed curve. Its length
is at most the hub perimeter plus a constant times
$\sum_i(\ell_i/(1-\nu_i)+\sum_n w_{i,n})$, which is finite.
The union of the interiors and apertures is its bounded interior:
every external arc is a boundary arc, and the only possible further
boundary points of the union are the tips and $(0,0)$, all on the curve.
This proves the asserted Jordan and rectifiability properties.
The rectangular decomposition is locally finite inside $\Omega$.

\section{Trace controls and summable end coefficients}

For a room $R=(0,l)\times(-w,w)$ with $l\ge w$ and central
aperture $\Gamma=\{0\}\times(-z,z)$ with $z\le w/4$,
\[
 |\av_\Gamma u-\av_R u|^2\le D_{ex}Q_R(u),\qquad
 D_{ex}=C\{l/w+(1+\log(w/z))^2\}.                         \tag{3.1}\label{eq:trace}
\]
To see this, start in the collar $(0,z)\times(-z,z)$.
After scaling the trace and Poincar\'e inequalities on a fixed
rectangle, its average differs from $\av_\Gamma u$ by at most
$C\|\nabla u\|_{L^2(R)}$. Increase the collar scale by factors
at most two until it reaches $w$. At consecutive scales the
average difference is bounded by the same quantity, using
Poincar\'e and the fact that their area ratio is uniformly bounded.
The number of stages is $O(1+\log(w/z))$. Comparing the final
collar average to the whole room average, apply the one-dimensional
Cauchy--Schwarz inequality to transverse averages along the length.
This gives the factor $\sqrt{l/w}$. The opposite end is obtained
by reflection. At the hub, all apertures are a fixed positive
distance from the corners. One can enlarge the collars to a
fixed scale and then use the fixed hub's Poincar\'e inequality,
obtaining $D_{eH}=C(1+\log(1/z_e))^2$.

There are two pertinent end coefficients:
\[
 c^{(1)}_{e,x}=\sqrt{k_eD_{ex}},\qquad
 c^{(2)}_{e,x}=L_e\sqrt{k_e/(3m_x)}.
\]
For a nonhub end in branch $i$, put $\rho=k_e/m_x\le M_i$.
Then $z_e/w_x=\rho L_e l_x$, so
\[
 c^{(1)}_{e,x}
 \le C\left[\sqrt{M_i}\,l_x+
 \sqrt{m_x}\left\{1+\sqrt{M_i}
       \big(1+\log^+(1/(L_e l_x))\big)\right\}\right].       \tag{3.2}\label{eq:alpha}
\]
Here $\sqrt{\rho}\log^+(1/\rho)$ is bounded. In deriving the first
term one uses $w_x=m_x/(2l_x)$. The first term in
\eqref{eq:alpha} is $O(\sqrt{M_i}\ell_i\nu_i^n)$ and
the second is $O_i(\sqrt{\zeta_i}(1+n)q_i^n)$, with fixed
$\ell_i,\nu_i,\delta_i,M_i$. The adjacent indices differ by
at most one. The second coefficient is bounded by
$\sqrt{M_i}L_e/\sqrt3$. At the hub both coefficients tend to
zero as $\zeta_i$ tends to zero with $\ell_i$ fixed.

Fix a small $\vartheta\in(0,1)$. For branch $i$ make the sum
of the $1/i$ powers of its end coefficients less than
$\vartheta 2^{-i}$, first shrinking $\ell_i$ and then shrinking
$\zeta_i$. The preceding geometric bounds justify these two
choices in that order. Also require
\[
 \sum_i\left(k_i^{\rm att}+
       k_i^{\rm att}/\sqrt{m_{i,0}}\right)<\vartheta .
                                                               \tag{3.3}\label{eq:small}
\]
Both summands tend to zero for fixed $i$ as $\zeta_i$ decreases.
All geometric conditions are compatible with these choices.
The coefficients have total sum less than $\vartheta$ and are
$p$-summable for every $p>0$: for $i\ge1/p$ the $p$ powers
are bounded by the $1/i$ powers, while finitely many other branches
are individually geometrically summable.

We will repeatedly use the following consequence. A series of
rank-one operators with norms bounded by such coefficients
converges in trace norm with norm at most their sum, and belongs
to every $\spclass_p$. Indeed, the decreasing rearrangement
of a sequence that is in $\ell^q$ for every $q>0$ decays faster
than any prescribed reciprocal power. The first $r$ rank-one
terms in that order approximate the sum in operator norm with
error at most the coefficient tail. Thus its singular values
also decay faster than every prescribed reciprocal power.
The same property is preserved by bounded left and right
multiplication, adjoints, and finite sums, by rank approximation.

\section{The graph and the oblique decomposition}

Use room values $c_x$ in $\ell^2(m)$ and set
\[
 q_G(c)=\sum_{e=(x,y)} k_e|c_y-c_x|^2 .
\]
In the normalized coordinates $\sqrt{m_x}\,c_x$, the internal
edges of branch $i$ alone produce the bounded operator
$J_i-g_{i,0}^{-1}P_{e_0}$: the off-diagonals follow from
\eqref{eq:geo}, and the diagonals follow from $J_i g_i=e_0$.
The root diagonal missing from the internal edges is restored
exactly by the attachment neck, since
$k_i^{\rm att}/m_{i,0}=g_{i,0}^{-1}$.
The hub diagonal and hub-to-root couplings are the only
remaining modification of $0_{\rm hub}\oplus J_*$.
They form a self-adjoint operator $V$ of rank at most two:
the off-diagonal terms are a single vector and its adjoint,
and the hub diagonal acts in their two-dimensional span,
or in the hub line alone if that vector vanishes.
Its trace norm is $O(\vartheta)$ by \eqref{eq:small}.
The form domains coincide: expansion over finitely many
branches gives the stated identity with bounded correction,
whose matrix sums converge absolutely on any $\ell^2$ vector,
and the nonnegative form sums increase to their limits.
It follows that the graph form is closed and its operator $G$ is
$0_{\rm hub}\oplus J_*+V$. The first-resolvent identity gives
a difference of rank at most two and trace norm $O(\vartheta)$.

Let $R:\ell^2(m)\to L^2(\Omega)$ be the isometry taking each
value to a room constant and zero on the necks. Put
$K_0=(\operatorname{ran}R)^\perp$. Instead of projecting onto
the interpolated functions, use $Bc=Rc+Ec$, where $Ec$ on each
neck is the linear interpolation of its two endpoint room
constants. A single end interpolation has rank one and norm
$(2z_e L_e/(3m_x))^{1/2}=c^{(2)}_{e,x}$. Thus
$E\in\bigcap_{p>0}\spclass_p$ with $\|E\|_1<\vartheta$.
The map
\[
 T:\ell^2(m)\oplus K_0\to L^2(\Omega),\qquad T(c,v)=Bc+v,
\]
is bounded and invertible: recover $c$ by the room averages
and then set $v=u-Bc$. In contrast, $T_0(c,v)=Rc+v$ is unitary.
Hence $W=T^*T$ satisfies $W-I\in\bigcap_{p>0}\spclass_p$ and
$\|W-I\|_1=O(\vartheta)$.

\begin{lemma}\label{lem:domains}
The inverse image of the Neumann form domain under $T$ is
\[
 T^{-1}H^1(\Omega)=D(q_G)\oplus(K_0\cap H^1(\Omega)).
\]
The form norm of $T(c,v)$ is equivalent to the sum form norm
of this decomposition. The restriction of $Q_\Omega$ to
$K_0\cap H^1(\Omega)$ defines an operator $D_0$ on $K_0$
with compact resolvent.
\end{lemma}

\begin{proof}
For $u\in H^1(\Omega)$ write $c_x$ for the room averages and
$b_{e,x}(u)$ for the aperture averages. Transverse averaging
and axial Cauchy--Schwarz give
$k_e|b_{e,y}(u)-b_{e,x}(u)|^2\le Q_{N_e}(u)$. Thus by the
end estimates,
\[
 q_G(c)\le
 3\sum_e Q_{N_e}(u)+3\sum_{e,x} k_e D_{ex} Q_{R_x}(u)
 \le C Q_\Omega(u).
\]
The last step uses the summability of the end coefficients;
it does not assume finite graph degree at the hub.
Moreover $\|c\|_{\ell^2(m)}\le\|u\|_2$. Conversely, for
$c\in D(q_G)$, the pieces of $Bc$ have matching traces at all
interior apertures, and their energies sum to $q_G(c)$.
Gluing is local, since a compact subset of $\Omega$ meets
only finitely many pieces; global square integrability and
finite energy then give $Bc\in H^1(\Omega)$. Subtracting this
function gives the stated form domain, and the same estimates
prove the equivalence of the two form norms.

The restricted form is closed. It is dense in $K_0$ since
one may approximate in each room by an interior smooth
function and adjust its integral with a fixed interior bump
to make it zero. On the necks one uses smooth functions
supported in their interiors. Finite sums of these functions
are dense.

For compactness let $v\in K_0\cap H^1(\Omega)$. Each
room has mean zero and hence
$\|v\|_{L^2(R_x)}^2\le C l_x^2 Q_{R_x}(v)$,
with the hub retained among the fixed rectangles. On a neck
write $b(t)$ for its transverse average. Transverse Poincar\'e
and the elementary estimate for the integral of $|b(t)|^2$
in terms of $b(0)$ and $\|b'\|_2^2$ give
\[
 \|v\|_{L^2(N_e)}^2
 \le C(L_e^2+z_e^2)Q_{N_e}(v)
       +C k_e L_e^2 D_{ex}Q_{R_x}(v).
\]
Take the end $x$ to be a nonhub end; its room average is zero
and \eqref{eq:trace} applies. Each nonhub room is used at most
twice. All coefficients outside finitely many rooms and necks
tend to zero. Thus the $L^2$ mass in the tails is uniformly
small on bounded form sets. Rellich compactness on the finitely
many retained rectangles proves compactness of the full
form embedding.
\end{proof}

The mixed part of the pulled-back energy has no contribution
on rooms. With the form polarized to be linear in the first
variable it is exactly
\[
 Q_\Omega(Bc,v)=
 \sum_{e=(x,y)}k_e(c_y-c_x)\,
          \overline{b_{e,y}(v)-b_{e,x}(v)}.                  \tag{4.1}\label{eq:mix}
\]
Indeed the axial derivative of $Bc$ is constant on a neck,
and transverse integration followed by the fundamental
theorem of calculus gives the aperture difference.
In the graph form norm with $1$ added, the functional
$\sqrt{k_e}(c_y-c_x)$ has norm at most one. In the restricted
form norm with $1$ added, the functional $\sqrt{k_e}b_{e,x}(v)$
has norm at most $c^{(1)}_{e,x}$ by \eqref{eq:trace}, since the room
averages of $v$ vanish. The mixed form and its adjoint therefore
become a rank-one series in the direct sum of these form
coordinates, with trace norm $O(\vartheta)$ and membership in every
$\spclass_p$.

\section{First-resolvent comparison}

Set $A_0=G\oplus D_0$ and $S=(A_0+1)^{-1/2}$.
In the $S$ coordinates the pullback under $T$ of the form of
$A+1$ is represented by $I+C$, where $C$ is the sum of the
mixed form operator in \eqref{eq:mix} and $S(W-I)S$.
Thus $C$ belongs to every $\spclass_p$ and
$\|C\|_1=O(\vartheta)$. The form-norm equivalence makes $I+C$
positive and boundedly invertible; one may also choose
$\vartheta$ so small that $\|C\|<1/2$. The weak inverse identity is
\[
 T^{-1}(A+1)^{-1}(T^*)^{-1}=S(I+C)^{-1}S .
\]
For instance, the right side applied to $f$ has the required
pulled-back form pairing against $Sh$ for every $h$.
The polar unitary $TW^{-1/2}$ then conjugates $(A+1)^{-1}$
to
\[
 W^{1/2}S(I+C)^{-1}S W^{1/2}.
\]
Both $(I+C)^{-1}-I=-(I+C)^{-1}C$ and
$W^{1/2}-I=(W-I)(W^{1/2}+I)^{-1}$ belong to every $\spclass_p$
and are $O(\vartheta)$ in trace norm. Expanding the last displayed
operator about $S^2$ proves the comparison with $A_0$.
In particular, no derivative or form-domain invariance of
$W^{1/2}$ is required: it occurs outside the resolvent.
The rank-two hub comparison and the preliminary perturbation on
$\ker H$ give Theorem~\ref{thm:main} with
$D=0_{\rm hub}\oplus D_0$, after reordering the direct sum.
Choose $\vartheta$ and then the zero-space perturbation small
enough for the prescribed trace norm. If $\HH=\{0\}$ the
hub rectangle on its own suffices.

The compact-resolvent summand has neither finite essential
spectrum nor an absolutely continuous part. The compact
difference of the bounded first resolvents preserves their
essential spectra by Weyl's theorem; their trace-class
difference preserves the absolutely continuous parts up to
unitary equivalence by the Kato--Rosenblum theorem
\cite{Kato,Rosenblum}. The map $t\mapsto(1+t)^{-1}$ and its inverse
are locally bi-Lipschitz on their finite and positive ranges,
respectively, so essential spectral points at finite energy
and the absolutely continuous spectral measures and
multiplicities translate back. The resolvent has no eigenvector
at zero, which corresponds to energy escaping to infinity.

\section{Prescribing the essential set and the multiplicity}

\begin{corollary}\label{cor:mult}
Let $F\subset[0,\infty)$ be closed, and let
$m:F\to\{0,1,2,\ldots,\infty\}$ be Lebesgue measurable.
A bounded rectifiable Jordan domain $\Omega$ can be chosen
so that $\sigma_{\ess}(-\Delta_\Omega^N)=F$ and the
absolutely continuous multiplicity equals $m$ almost everywhere
on $F$ and vanishes almost everywhere outside it.
\end{corollary}

\begin{proof}
If $F$ is empty, use a rectangle. Otherwise take a countable
dense list in $F$ and repeat every listed point infinitely often
to form the diagonal of a nonnegative self-adjoint operator $P$.
Its essential spectrum is $F$ and it has no absolutely continuous
part. For $j\ge1$ put $F_j=\{t\in F:m(t)\ge j\}$. The operator
\[
 P\ \oplus\ \bigoplus_{j\ge1}
         M_t\big|_{L^2(F_j,dt)}
\]
has essential spectrum $F$ and absolutely continuous multiplicity
$m$, since the multiplicity at $t$ counts the sets $F_j$ that
contain $t$. Null sets can be discarded. Apply
Theorem~\ref{thm:main}.
\end{proof}

In particular the essential set can be unbounded, can contain
isolated points, and can have infinitely many gaps. One may require
absolutely continuous spectral measure on a positive-measure subset
with empty interior, with the specified multiplicity, not merely a
specified closed support. This statement makes no arbitrary
prescription of singular continuous spectrum or embedded
eigenvalues. The kernel of the connected domain's Neumann form
consists only of constants; the result is a resolvent comparison,
not an identification of the entire pure point part.

\par\bigskip\noindent AI tools used: ChatGPT
\end{document}